\documentclass[11pt,a4paper]{article}
\usepackage{jheppub}
\usepackage{hyperref}
\usepackage{amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\makeatletter
\renewcommand{\@fpheader}{}
\makeatother
\renewcommand{\afterLogoSpace}{}
\renewcommand{\afterProceedingsSpace}{\vskip 12pt}
\renewcommand{\afterTitleSpace}{\vskip 15pt}
\renewcommand{\afterRuleSpace}{\vskip 12pt}
\renewcommand{\afterAuthorSpace}{\vskip 15pt}
\renewcommand{\afterAffiliationSpace}{}
\renewcommand{\afterEmailSpace}{}
\renewcommand{\afterAbstractSpace}{\vskip 13pt}
\renewcommand{\afterKeywordsSpace}{\vskip 13pt}
\renewcommand{\afterTocRuleSpace}{\clearpage}
\toccontinuoustrue
\hypersetup{
  colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,pdfborder={0 0 0},
  bookmarksdepth=2,
  pdftitle={The Higher-Level Framing Identity for Generalized Macdonald Functions},
  pdfauthor={Wentao Zeng},
  pdfkeywords={generalized Macdonald functions, framing operator, quantum toroidal algebra, plane partitions}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\ar}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\DeclareMathOperator{\ad}{ad}
\allowdisplaybreaks[2]
\title{The Higher-Level Framing Identity\\for Generalized Macdonald Functions}
\author{Wentao Zeng}
\newcommand{\CT}{\operatorname{CT}}
\newcommand{\Up}{\mathsf U}
\newcommand{\Dn}{\mathsf D}
\newcommand{\empn}{\boldsymbol\varnothing}
\newcommand{\vo}{\boldsymbol v}
\newcommand{\wo}{\boldsymbol w}
\newcommand{\uo}{\boldsymbol u}
\newcommand{\ddo}{\boldsymbol d}
\newcommand{\rvs}{\mathrm{rev}}
\newcommand{\un}{\mathbf 1}
\newcommand{\VX}{\mathsf X}
\newcommand{\cV}{\mathcal V}
\newcommand{\cW}{\mathcal W}
\newcommand{\cY}{\mathcal Y}
\newcommand{\Res}{\operatorname*{Res}}
\abstract{We prove the framing conjecture of Bourgine, Cassia and Stoyan for generalized Macdonald functions at every finite level. This supplies the vacuum identity needed to complete their proof of the higher-level Garsia--Haiman--Tesler formula. For a product of exponentials with one independent parameter in each alphabet, we compute the action of the generating series of elementary symmetric functions of the box weights. A degree bound in each alphabet fixes the spectral monomials, and parameter inversion determines their coefficients. For generic $q,t$ the resulting vector identities extend to all nonzero spectral parameters. The Cauchy formula then factors the dependence of a specialized generalized Macdonald function on a single variable. At geometric spectral parameters we obtain a sum over plane partitions of bounded height with two such factors.}
\begin{document}
\maketitle

\section{Introduction}

How does the framing operator act on a product of exponentials with an independent parameter in each Fock space? Its eigenvalue on a generalized Macdonald function is the product of the box weights. In one alphabet the ordinary Macdonald evaluation formula~\cite{Mac} determines its action on the exponential. In a tensor product the Hamiltonian transfers degree between alphabets. Bourgine, Cassia and Stoyan~\cite{BCS} conjectured that a triangular change of the power sums accounts for all these transfers. They proved the identity at level one and checked it in low degrees at levels two through six. We prove it in every degree at every finite level.

In the Garsia--Haiman--Tesler identity~\cite{GHT}, an operator built from framing, multiplication and translation takes a spherical Macdonald function to a specialized Cauchy kernel. Bourgine, Cassia and Stoyan~\cite{BCS} formulated the higher-level identity with a Whittaker vector in place of this kernel. They derived the positive-current recursion from a quantum toroidal intertwiner and reduced the proof to matching the two vacuum vectors. This last step requires the framing identity with all auxiliary parameters equal. Theorem~\ref{1} supplies it. In corollary~\ref{4} we give the normalization and the uniqueness argument that extend the vacuum equality to every tuple of partitions.

Let $q,t$ be independent and write $s=t^{-1}$, $r=t/q$, so that $qsr=1$. Fix $L\ge1$. The power sums $p_{a,k}$ in layer $a$ have degree $k$. Work in the degree completion of their polynomial algebra over $\Q(q,t,\uo)$, with independent spectral parameters $\uo=(u_1,\ldots,u_L)$. Define
\begin{equation}\label{1.1}
 p'_{a,k}=p_{a,k}+(1-r^k)\sum_{b<a}p_{b,k},\qquad
 p_{a,k}=p'_{a,k}-(1-r^k)\sum_{b<a}r^{(a-b-1)k}p'_{b,k}.
\end{equation}
For an $L$-tuple $T=(\lambda^1,\ldots,\lambda^L)$ of partitions the box $b=(a,i,j)$ has weight $x_b=u_a q^{j-1}s^{i-1}$. Rows and columns start at one. Let $G_T=G_T(X\mid\uo)$ be the monic right generalized Macdonald function~\cite{BCS,FOS}. We give the Hamiltonian and its spectrum in \eqref{2.1}. Put
\begin{equation}\label{1.2}
 \nabla G_T=\left(\prod_{b\in T}x_b\right)G_T,\qquad
 \Delta_\pm(z)G_T=\left(\prod_{b\in T}(1-zx_b^{\pm1})\right)G_T.
\end{equation}
An empty product is one. For lists of scalars $\vo,\wo$ write
\begin{equation}\label{1.3}
 A(\vo)=\exp\left(\sum_{a,k}\frac{v_a^k p_{a,k}}{k(1-q^k)}\right),\qquad
 B(\wo)=\exp\left(-\sum_{a,k}\frac{(-w_a)^k p'_{a,k}}{k(1-q^k)}\right),
\end{equation}
where $1\le a\le L$ and $k\ge1$. Products and quotients of parameter lists are componentwise. The letters $A,B$ will also denote the corresponding multiplication operators.

\begin{theorem}\label{1}
For independent $\vo,\wo$ one has
\begin{align}
 \nabla A(\vo)&=B(\uo\vo),&
 \nabla^{-1}B(\wo)&=A(\wo/\uo),\label{1.4}\\
 \Delta_+(z) A(\vo)&=A(\vo)B(-z\uo\vo),&
 \Delta_-(z) B(\wo)&=B(\wo)A(-z\wo/\uo).
 \label{1.5}
\end{align}
These are identities of vectors in the degree completion. In each degree the operators $\nabla$ and $\Delta_+(z)$ are polynomial in the spectral parameters, and $\nabla^{-1}$ and $\Delta_-(z)$ are polynomial in their inverses. Thus the identities specialize to arbitrary nonzero spectral parameters at fixed generic $q,t$.
\end{theorem}

To compare conventions, use $L$ for the level denoted by $r$ in~\cite{BCS}, set $(q_1,q_2,q_3)=(s,q,r)$ and $\gamma^2=r$, and let $L_0$ count total degree. Their vertical framing element acts by $(-\gamma^{-1})^{L_0}\nabla$. Replace $\vo$ by $-\vo$ in \eqref{1.4} and put $u'_a=-\gamma^{-1}u_av_a$. Expanding the primed power sums gives
\begin{equation}\label{1.6}
 (-\gamma^{-1})^{L_0}\nabla A(-\vo)
 =\exp\left(-\sum_{a,k}\frac{p_{a,k}}{k(1-q^k)}
 \left((u'_a)^k+(1-r^k)\sum_{b>a}(u'_b)^k\right)\right).
\end{equation}
Equation \eqref{1.6} is precisely the framing conjecture of Bourgine, Cassia and Stoyan~\cite{BCS}. The second equality in \eqref{1.4} follows from the first by setting $\wo=\uo\vo$ and applying $\nabla^{-1}$. In degree $n$ the coefficient of $(-z)^n$ in $\Delta_+(z)$ is $\nabla$. For a common auxiliary parameter, the action of $\Delta_+(z)$ on the exponential was obtained in~\cite{BCS} assuming the conjecture. Equation \eqref{1.5} gives every coefficient for independent $v_a$, including $H$ as the coefficient of $-z$ in $\Delta_+(z)$. The reciprocal formula follows by parameter inversion.

The continuation to coincident spectral parameters concerns the operators in a fixed power-sum basis. Individual $G_T$ can have poles there. We use generic spectral parameters for the identity between individual vectors in corollary~\ref{4}.

At level two the coefficients of $v_2$ and $v_1v_2$ in \eqref{1.4} give
\[
\begin{aligned}
 \nabla p_{2,1}&=u_2\bigl(p_{2,1}+(1-r)p_{1,1}\bigr),\\
 \nabla(p_{1,1}p_{2,1})&=u_1u_2\bigl(p_{1,1}p_{2,1}+(1-r)p_{1,1}^2\bigr).
\end{aligned}
\]
The term $p_{1,1}^2$ lies entirely in the first layer and still carries $u_1u_2$. In every degree it is the input that fixes the spectral monomial. We prove this by bounding the degree in each $v_a$ separately after conjugation. Repeating the argument with inverse parameters fixes the coefficients of all terms of lower layer degree.

Through the Cauchy identity, the first formula of \eqref{1.5} is equivalent to the factorization of the $z$-dependence in proposition~\ref{5}. The value at $z=0$ remains a separate factor. At level two we compare with the topological locus of~\cite{KM,ZenFac}. In section~4 we take $u_a=r^{a-1}$ and apply the evaluation twice to a Cauchy sum over nested tuples. These tuples label plane partitions of height at most $L$ in the resonant Fock representations~\cite{FFJMM,FJMM,Zen}. We use the reversal factor of~\cite{SchurFusion} to express both evaluations in the same order.

\section{Proof of the framing identity}

\subsection{Box moments and conjugation}

Let $\partial_{a,k}$ denote differentiation with respect to $p_{a,k}$ and take the constant term in $\xi$ in the following order of factors~\cite{BCS},
\begin{align}
 V_a(\xi)&=\exp\left(\sum_{k\ge1}\frac{1-s^k}{k}p'_{a,k}\xi^k\right)
 \exp\left(\sum_{k\ge1}(q^k-1)\partial_{a,k}\xi^{-k}\right),\notag\\
 H&=\sum_a\frac{u_a(1-\CT_\xi V_a(\xi))}{(1-q)(1-s)},\qquad
 HG_T=\left(\sum_{b\in T}x_b\right)G_T.
 \label{2.1}
\end{align}
In fixed degree the constant term is a finite sum. Order the layer degrees by $\boldsymbol e\preceq\ddo$ if they have equal total degree and $\sum_{a\ge j}e_a\le\sum_{a\ge j}d_a$ for every $j$. In products of monic Macdonald functions $P_T=\prod_a P_{\lambda^a}(X_a;q,t)$ the part of $H$ preserving the layer degrees is diagonal by the ordinary eigenvalue formula~\cite{Mac}. Every transfer in \eqref{2.1} decreases the layer degrees in this order. Distinct tuples have distinct eigenvalues over the parameter field. This defines $G_T$ by the condition that $G_T-P_T$ has strictly smaller layer degrees.

Liu, Wang, Yang and Zhao~\cite{LWYZ} expressed higher Hamiltonians through iterated commutators and wrote the spectra of their rotation operators as the two products defining $\Delta_\pm$ in \eqref{1.2}. The zero modes of the positive and negative currents have the same eigenlines~\cite{BCS,Mickler}. We recover the box moments from the one-box rules below, as in the study of spectral denominators and resonant eigenspaces~\cite{Denominators,Resonance}. This derivation lets us track each occurrence of $u_a$ through conjugation by $A(\vo)$.

Write $E_m$ for the coefficient of $(-z)^m$ in $\Delta_+(z)$. We need a bound for each $v_a$ separately, valid on all vectors.
\begin{lemma}\label{2}
The entries of $E_m$ are homogeneous polynomials of degree $m$ in $\uo$. Every monomial $\uo^{\ddo}\vo^{\boldsymbol e}$ in
\begin{equation}\label{2.2}
 A(\vo)^{-1} E_m A(\vo)
\end{equation}
has $|\ddo|=m$ and $0\le e_a\le d_a$ for each $a$.
\end{lemma}

\begin{proof}
For an ordinary partition $\lambda$ write $\chi_c=q^{j-1}s^{i-1}$ at $c=(i,j)$. Let $A_\lambda,R_\lambda$ be its addable and removable sets. The two expressions
\begin{align}
 \Psi_\lambda(Z)&=\frac{1-r/Z}{1-1/Z}\prod_{c\in\lambda}g(Z/\chi_c),\qquad
 g(y)=\prod_{\tau\in\{q,s,r\}}\frac{1-\tau y}{1-\tau^{-1}y},
 \notag\\
 &=\prod_{c\in A_\lambda}\frac{1-r\chi_c/Z}{1-\chi_c/Z}
   \prod_{c\in R_\lambda}\frac{1-r^{-1}\chi_c/Z}{1-\chi_c/Z}
 \label{2.3}
\end{align}
agree by cancellation along rows. Put
\[
 \Up=\sum_a p_{a,1},\qquad \Dn=\sum_a r^{a-1}\partial_{a,1},\qquad
 \Phi_T(Z)=\prod_a\Psi_{\lambda^a}(Z/u_a).
\]
For a box $b$ in layer $a$ let $\psi_{\lambda^a}(b)$ be the ordinary coefficient for adding it by $p_1$, and $\psi^*_{\lambda^a+b}(b)$ that for removing it by $\partial_{p_1}$. The generalized Pieri rules~\cite{BCS} follow from the Mukad\'e matrix elements~\cite{FOS} independently of the framing identity. They read
\begin{align}
 \Up G_T&=\sum_b A_b(T)G_{T+b},&
 A_b(T)&=\psi_{\lambda^a}(b)\prod_{c>a}\Psi_{\lambda^c}(x_b/u_c),\notag\\
 \Dn G_S&=\sum_b B_b(S-b)G_{S-b},&
 B_b(T)&=\psi^*_{\lambda^a+b}(b)\prod_{c<a}\Psi_{\lambda^c}(x_b/u_c).
 \label{2.4}
\end{align}
Here the sums are over ordinary additions and removals in the individual layers. At an addition the residue of $\Phi_T(Z)\,dZ/Z$ is $(1-r)A_b(T)B_b(T)$. Indeed the addable corner itself gives $1-r$ in \eqref{2.3}. For rows $h<i$ put $y=q^{\lambda_h^a-j+1}t^{i-h}$. The row factors at the pole give
\[
 \prod_{h<i}\frac{(1-ry)(1-y/t)}{(1-y)(1-y/q)}=\psi_{\lambda^a}(b).
\]
In equal rows the absent corners cancel in adjacent factors. The factors on the other side of the corner give the same row product for the transposed addition with $q,s$ exchanged. This is $\psi^*_{\lambda^a+b}(b)$ by the dual Pieri rule~\cite{Mac}. Indeed, putting $\beta_\lambda=\langle P_\lambda,P_\lambda\rangle_{q,t}^{-1}$, adjointness gives
\[
 \psi^*_{\lambda+b}(b)=
 \frac{1-t}{1-q}\frac{\beta_\lambda}{\beta_{\lambda+b}}\psi_\lambda(b).
\]
The hook factors in this ratio cancel the row product above and leave the transposed product. At a removal the residue is $-(1-r)A_b(T-b)B_b(T-b)$ since $g(1)=-1$.

By \eqref{2.1} and \eqref{2.4}, replacing $\Up$ by $(\ad H)^j\Up$ multiplies each addition coefficient by $x_b^j$. In a transition between distinct tuples the initial and final tuples fix that box. The off-diagonal entries of $[\Dn,(\ad H)^j\Up]$ therefore vanish since $[\Dn,\Up]$ is scalar. On the diagonal, additions and removals enter with opposite signs. Expanding the simple fractions of $\Phi_T(Z)$ at infinity now gives
\begin{equation}\label{2.5}
 (1-r)[\Dn,(\ad H)^j\Up]G_T=([Z^{-j}]\Phi_T(Z))G_T,\qquad j\ge1.
\end{equation}
The constant term of $\Phi_T$ there is one. From \eqref{2.3},
\begin{equation}\label{2.6}
 j[Z^{-j}]\log\Phi_T(Z)=(1-r^j)\sum_a u_a^j+
 \left(\sum_{\tau\in\{q,s,r\}}(\tau^j-\tau^{-j})\right)\sum_{b\in T}x_b^j.
\end{equation}
The multiplier of the last sum is nonzero. Taking the formal logarithm of the operator series with constant term one and coefficients \eqref{2.5}, then using Newton's identities, constructs $E_m$. Each factor of spectral degree $j$ contributes exactly $j$ to the grading of this construction. In particular it yields polynomial operators, without division by an eigenvalue difference.

Conjugation by $A$ fixes $\Up$ and shifts $\Dn$ by a scalar, which drops out of \eqref{2.5}. It replaces each vertex by
\begin{equation}\label{2.7}
 A(\vo)^{-1}V_a(\xi) A(\vo)=(1-v_a/\xi)V_a(\xi).
\end{equation}
Thus one occurrence of $u_a$ in $H$ brings at most one $v_a$ and no other $v_c$. The vacuum term in \eqref{2.6} brings none. Sums, products and commutators preserve the bound with degrees added in products. This proves the lemma.
\end{proof}

\subsection{Inverting the parameters}

The degree bound determines the spectral monomial but leaves an unknown vector in the power sums. To determine that vector we need the same bound for reciprocal box weights on the original eigenlines. We give the change of variables that exchanges the two zero modes of~\cite{BCS} and carries the exponential in lemma~\ref{2} to $B$.
\begin{lemma}\label{3}
Replace $(q,s,r,u_a)$ by $(q^{-1},s^{-1},r^{-1},u_a^{-1})$ and use the power sums
\begin{equation}\label{2.8}
 \widetilde p_{a,k}=(s r^{1-a})^k p'_{a,k},\qquad
 \widetilde p'_{a,k}=(s r^{1-a})^k p_{a,k}.
\end{equation}
The resulting Hamiltonian has the same eigenlines, with eigenvalues $\sum_{b\in T}x_b^{-1}$. For $\widetilde v_a=-r^a w_a$ one has
\begin{equation}\label{2.9}
 \widetilde A(\widetilde{\vo})=B(\wo),\qquad
 \widetilde B(\widetilde{\uo}\widetilde{\vo})=A(\wo/\uo).
\end{equation}
\end{lemma}
\begin{proof}
The second expression in \eqref{2.8} follows from the inverse in \eqref{1.1}. Substitution gives \eqref{2.9}, using $1/(1-q^{-k})=-q^k/(1-q^k)$ and $qsr=1$. The opposite vertex is the negative current of~\cite{BCS} up to a rescaling of its argument. After rescaling, which does not affect the constant term, it is
\begin{equation}\label{2.10}
 W_a(\eta)=\exp\left(-\sum_{k\ge1}\frac{1-s^k}{k}p_{a,k}\eta^k\right)
 \exp\left(\sum_{k\ge1}r^k(1-q^k)\partial'_{a,k}\eta^{-k}\right),
\end{equation}
where $\partial'_{a,k}$ differentiates in the primed variables.

To check commutation, $V_a$ and $W_b$ commute for $a\ne b$. For $a=b$ move all derivatives to the right, writing $N_a(\xi,\eta)$ for the resulting normally ordered product. The two orders have scalar factors expanded at zero and infinity in $y=\eta/\xi$ from the same rational function
\[
 F(y)=\frac{(1-qy)(1-sy)}{(1-y)(1-y/r)}=F(r/y).
\]
Its two simple fractions in $1-y$ and $1-y/r$ have opposite coefficients since $F(0)=F(\infty)=1$. For a fraction $1/(1-y/c)$ the difference of expansions is $\sum_{j\in\Z}(y/c)^j$, which substitutes $\eta=c\xi$ in the double constant term. By \eqref{1.1},
\[
 N_a(\xi,r\xi)=N_{a+1}(\xi,\xi)\qquad(1\le a<L).
\]
Indeed both have creation coefficients $(1-s^k)(1-r^k)\sum_{b\le a}p_{b,k}/k$ and derivative coefficients $-(1-q^k)(1-r^k)\sum_{b>a}r^{(b-a-1)k}\partial_{b,k}$ at $\xi^k$ and $\xi^{-k}$ respectively. At the ends $N_1(\xi,\xi)$ has only derivatives and $N_L(\xi,r\xi)$ only multiplication, each with constant term one. The weights $u_au_a^{-1}$ cancel and the commutator telescopes. All calculations with the two expansions may be tested between fixed homogeneous components, where the normal product is a Laurent polynomial.

Simplicity now identifies the eigenlines. The inverse change is triangular in layer degrees and its diagonal rescales each homogeneous layer by a scalar. The ordinary equality $P_\lambda(q^{-1},t^{-1})=P_\lambda(q,t)$ follows from the scalar change of the Macdonald inner product in fixed degree~\cite{Mac}. The leading terms therefore identify the labels as stated.
\end{proof}

\subsection{Determination of the coefficients}

Write $A_{\ddo}=[\vo^{\ddo}]A$ and $B_{\ddo}=[\wo^{\ddo}]B$. For $|\ddo|=m$ the operator $E_m$ kills every homogeneous component below degree $m$, and it equals $\nabla$ in degree $m$. Apply \eqref{2.2} to $1$. The result has no term of $\vo$-degree below $m$. For a surviving monomial the inequalities
\[
 m\le \sum_a e_a\le\sum_a d_a=m,\qquad d_a-e_a\ge0
\]
force $e_a=d_a$ separately in every layer. This is where the componentwise bound in lemma~\ref{2} is essential. In degree $m$ the factor $A^{-1}$ contributes only its constant term. Applying the same argument with lemma~\ref{3} gives
\begin{equation}\label{2.11}
 \nabla A_{\ddo}=\uo^{\ddo} C_{\ddo},\qquad
 \nabla^{-1}B_{\ddo}=\uo^{-\ddo} D_{\ddo}
\end{equation}
for vectors $C_{\ddo},D_{\ddo}$ independent of all spectral parameters. The rescalings in \eqref{2.8} and \eqref{2.9} do not involve these parameters.

In layer degrees $\ddo$ the diagonal block of $\nabla$ is $\uo^{\ddo}$ times the tensor product of the one-layer operators at weight one. The one-layer identity takes $h_m[X/(1-q)]$ to $e_m[X/(1-q)]$, with the brackets denoting $p_k\mapsto p_k/(1-q^k)$. To see this, specialize the second alphabet in the ordinary Cauchy formula at $p_k=(1-y^k)/(1-t^k)$. The evaluation~\cite{Mac} is
\begin{equation}\label{2.12}
 P_\lambda[(1-y)/(1-t)]
 =\frac{\prod_{(i,j)\in\lambda}(t^{i-1}-yq^{j-1})}
 {\prod_{(i,j)\in\lambda}(1-q^{\lambda_i-j}t^{\lambda'_j-i+1})}.
\end{equation}
In degree $m$ compare the constant term and the coefficient of $(-y)^m$. Their ratio on each eigenline is the product of its box weights.

Now $A_{\ddo}$ is the product of the complete functions above. By \eqref{1.1}, $B_{\ddo}$ has the product of the elementary functions as its top component and only smaller layer degrees otherwise. Consequently $C_{\ddo}-B_{\ddo}$ and $A_{\ddo}-D_{\ddo}$ are supported in layer degrees strictly below $\ddo$. They satisfy
\begin{equation}\label{2.13}
 \nabla(A_{\ddo}-D_{\ddo})=\uo^{\ddo}(C_{\ddo}-B_{\ddo}).
\end{equation}
If the input is nonzero choose a maximal layer degree $\boldsymbol e$ in its support. In this component the left side is $\uo^{\boldsymbol e}$ times a nonzero vector independent of $\uo$, by invertibility of the ordinary operators. The right side has only $\uo^{\ddo}$. This contradiction proves \eqref{1.4}.

The last argument works for any triangular operator on a finite direct sum of graded spaces whose diagonal blocks are distinct monomials times invertible parameter-independent maps. Once the operator and its inverse separate the same input degree as in \eqref{2.11}, agreement on the top block forces agreement on every lower block. This comparison must be made before specializing the parameters, since the monomials may then coincide.

Every term of \eqref{2.2} applied to $1$ has the same power-sum degree as its $\vo$-degree. Hence the degree $m$ component gives the entire vector. It equals $\sum_{|\ddo|=m}(\uo\vo)^{\ddo} B_{\ddo}$. Summing in $(-z)^m$ gives the first formula of \eqref{1.5}, and inversion gives the second. Lemmas~\ref{2} and~\ref{3} also give the regularity of all four operators. This proves theorem~\ref{1}.

\section{The Garsia--Haiman--Tesler identity and evaluation}

\subsection{The higher-level identity}

We keep $q,t,\uo$ independent and adjoin $\gamma$ with $\gamma^2=r$. The free weights $\vo$ in the Garsia--Haiman--Tesler identity of~\cite{BCS} are our $\uo$. Their spherical generalized Macdonald function $\widetilde P_T$ is denoted here by $\widetilde G_T$. Put
\begin{equation}\label{3.1}
 d_T=\prod_a P_{\lambda^a}[\varepsilon_\varnothing],
 \qquad p_k[\varepsilon_\varnothing]=\frac{1}{t^k-1},
 \qquad \widetilde G_T=G_T/d_T .
\end{equation}
To fix the sign and the hook factors in this convention~\cite{Mickler}, take the coefficient of $y^{|\lambda|}$ in \eqref{2.12}. The leading part of $(1-y^k)/(1-t^k)$ is $y^k/(t^k-1)$, so
\[
 P_\lambda[\varepsilon_\varnothing]
 =\prod_{(i,j)\in\lambda}
 \frac{-q^{j-1}}{1-q^{\lambda_i-j}t^{\lambda'_j-i+1}}\ne0 .
\]
Define the translation $\mathcal T$ and the operator $\cV$ by
\begin{equation}\label{3.2}
 \mathcal T=\exp\left(\sum_{a,k}
 \frac{(-1)^k r^{(a-1)k}}{1-t^k}\partial_{a,k}\right),
 \qquad
 \cV=\nabla A(-\un)\,t^{-L_0}\mathcal T\,\nabla .
\end{equation}
Here $\un=(1,\ldots,1)$. The translation acts on polynomials, and $\cV$ takes values in the degree completion.

To specify the Whittaker vector, let $\mathcal I_T$ be the vacuum image under the component of the intertwiner in~\cite{BCS} with vertical label $T$,
\[
 \mathcal I_T=\Phi_T^{(L,\boldsymbol n_{-1})}
 [\boldsymbol\eta,\uo,\boldsymbol w^{\rm II}]\,|0\rangle,\qquad
 \eta_a=\gamma^{L+1-2a},\qquad
 w^{\rm II}_{i,j}=\gamma^{L-i}u_{L-i+j}
 \quad(1\le j\le i<L),
\]
where $\boldsymbol n_{-1}=(-1,\ldots,-1)$. Thus the outgoing horizontal weights are $-\gamma^{2a-L}\eta_a u_a=-\gamma u_a$. Write
\[
 \cY_\lambda(Z)=
 \frac{\prod_{c\in A_\lambda}(1-\chi_c/Z)}
      {\prod_{c\in R_\lambda}(1-\chi_c/(rZ))},\qquad
 \Psi_\lambda(Z)=\frac{\cY_\lambda(Z/r)}{\cY_\lambda(Z)} .
\]
With the modified Nekrasov factor of~\cite{BCS}, put
\begin{align}
 \widetilde N_{\lambda,\mu}(y)
 &=\prod_{c\in\lambda}\left(1-\frac{r}{y\chi_c}\right)
   \prod_{c\in\mu}\cY_\lambda(\chi_c/y),\notag\\
 N_T&=\prod_{a<b}\widetilde N_{\lambda^a,\lambda^b}(u_a/u_b),
 &\cW_T&=(-\gamma)^{-|T|}N_T^{-1}\mathcal I_T .
 \label{3.3}
\end{align}
Indeed the factor denoted by $G_T^*(\uo)$ in~\cite{BCS} is $\gamma^{\sum_a(L-a)|\lambda^a|}/N_T$, and the power of $\gamma$ cancels in the spherical Whittaker vector.

\begin{corollary}\label{4}
For every $L\ge1$, generic spectral parameters and every ordered $L$-tuple $T$ of partitions, the higher-level Garsia--Haiman--Tesler identity of Bourgine, Cassia and Stoyan~\cite{BCS} holds in the form
\begin{equation}\label{3.4}
                 \cV\,\widetilde G_T=\cW_T .
\end{equation}
\end{corollary}

\begin{proof}
Write $\VX(\xi)=\sum_a u_a V_a(\xi)=\sum_{m\in\Z}\VX_m\xi^{-m}$. We use the vacuum component at the critical weights and the covariance under the positive current, both from the intertwiner construction in~\cite{BCS}. In our conventions they read
\begin{align}
 \mathcal I_{\empn}&=\exp\left(-\sum_{a,k}\frac{u_a^k p'_{a,k}}{k(1-q^k)}\right),\notag\\
 -\gamma\VX_m \mathcal I_T&=\sum_{b} x_b^m R_T(b) \mathcal I_{T+b},
 & R_T(b)&=\Res_{Z=x_b}\frac{dZ}{Z\prod_c\cY_{\lambda^c}(Z/u_c)}
 \qquad(m\ge0).
 \label{3.5}
\end{align}
The factor $-\gamma$ comes from the outgoing weights. The second line follows by applying the current to the outgoing side of the intertwiner. On the incoming horizontal vacuum the modes with $m\ge0$ vanish, leaving only the vertical action. Neither relation in \eqref{3.5} uses the framing conjecture.

At an addition $b$ in layer $a$, the variation of the two products in \eqref{3.3} gives
\[
 \frac{N_{T+b}}{N_T}=
 \prod_{c<a}\cY_{\lambda^c}(x_b/u_c)
 \prod_{c>a}\cY_{\lambda^c}(x_b/(ru_c)).
\]
For the first argument of $\widetilde N$ this follows by using
$\widetilde N_{\lambda,\mu}(y)=\widetilde N_{\mu,\lambda}(r/y)$~\cite{BCS}.
The one-layer residue at $b$ is $(t-1)\psi_{\lambda^a}(b)d_{T+b}/d_T$ by the spherical Pieri rule~\cite{BCS}. Consequently
$R_T(b)N_{T+b}/N_T=(t-1)A_b(T)d_{T+b}/d_T$.
For $Z_T=d_T\cW_T$ we obtain
\begin{equation}\label{3.6}
 Z_{\empn}=B(-\uo),\qquad
 \VX_m Z_T=(t-1)\sum_b x_b^m A_b(T) Z_{T+b}\qquad(m\ge0).
\end{equation}

We now derive the same recursion for $\cV G_T$. Set $M=A(-\un)t^{-L_0}\mathcal T$. Conjugation by $A(-\un)$ gives the factor $1+\xi^{-1}$ by \eqref{2.7}. The translation $\mathcal T$ shifts every $p'_{a,k}$ by $(-1)^k/(1-t^k)$, since
$r^{(a-1)k}+(1-r^k)\sum_{b<a}r^{(b-1)k}=1$. Hence
\[
 \mathcal T\VX(\xi)\mathcal T^{-1}=(1+\xi/t)\VX(\xi),
 \qquad \VX(\xi)t^{-L_0}=t^{-L_0}\VX(t\xi).
\]
Combining these identities on a polynomial input gives
\[
 \VX(\xi)M=\frac{1+\xi^{-1}}{1+\xi}\,M\VX(t\xi)
          =\xi^{-1}M\VX(t\xi),\qquad
 \VX_j M=t^{1-j}M\VX_{j-1}.
\]
The quotient is expanded at $\xi=0$. From \eqref{2.1} and \eqref{2.4},
\begin{align*}
 \VX_0&=\sum_a u_a-(1-q)(1-s)H,&
 [\Dn,\VX_j]&=(1-s)\VX_{j+1},\\
 \VX_{-1}&=(1-s)[H,\Up]=(1-s)\nabla\Up\nabla^{-1},&
 \VX_1&=-(1-q)[\Dn,H]=-(1-q)\nabla^{-1}\Dn\nabla .
\end{align*}
Indeed $[\VX_0,\Up]=(q-1)\VX_{-1}$, and adding or removing a box changes the framing eigenvalue by the corresponding factor or its inverse. Using $j=0,1$ in the formula for $\VX_j M$ gives
\begin{equation}\label{3.7}
 \VX_0\cV=(t-1)\cV\Up,\qquad
 \Dn\cV=-\frac{1}{1-q}\cV\VX_0 .
\end{equation}
If $\VX_m\cV=\cV J_m$, then
\[
 (1-s)\VX_{m+1}\cV
   =\Dn\cV J_m-\VX_m\Dn\cV
   =\frac{\cV[J_m,\VX_0]}{1-q}
   =(1-s)\cV[H,J_m].
\]
Starting at $J_0=(t-1)\Up$ in \eqref{3.7} gives
\[
 \VX_m\cV=(t-1)\cV(\ad H)^m\Up\qquad(m\ge0).
\]
By \eqref{2.4} these are precisely the relations in \eqref{3.6} for $\cV G_T$. The vacuum equality $\cV 1=\nabla A(-\un)=B(-\uo)$ follows from \eqref{1.4}.

For any fixed $T$ the addable weights $x_b$ are distinct and $A_b(T)\ne0$ over the parameter field. If there are $p$ additions, the equations for $0\le m<p$ have a Vandermonde matrix $(x_b^m)_{m,b}$ times an invertible diagonal matrix. They determine every successor from $Z_T$. Induction proves $\cV G_T=d_T\cW_T$, hence \eqref{3.4}. This completes the proof of the formula in~\cite{BCS}.
\end{proof}

\subsection{Evaluation with independent parameters}

Write $\beta_T=\prod_a\beta_{\lambda^a}$ and use the superscript $\rvs$ for the reversal of a list. The two orders of the generalized Macdonald functions in the Cauchy identity~\cite{BCS} will be important,
\begin{align}
 K(X,Y)&=\exp\left(\sum_{a,k}\frac{1-t^k}{k(1-q^k)}p_{L+1-a,k}(X)p'_{a,k}(Y)\right)
 \notag\\
 &=\sum_T\beta_T G_{T^\rvs}(X\mid\uo^\rvs)G_T(Y\mid\uo).
 \label{3.8}
\end{align}
For completeness, the prime in the exponent can be moved from $p_{a,k}(Y)$ to $p_{L+1-a,k}(X)$ by reversing the triangular sum. It follows from \eqref{2.1} that
\[
 V^X_{L+1-a}(\xi)K=V^Y_a(t/\xi)K.
\]
Taking constant terms gives $H_X(\uo^\rvs)K=H_Y(\uo)K$. Simplicity pairs $G_T$ with $G_{T^\rvs}$. To fix the coefficients, read the $X$ layers in reverse order and retain equal layer degrees in $X$ and $Y$. Corrections to the leading terms increase the suffix sums in $X$ or decrease them in $Y$, strictly at some cut. Thus only the leading terms survive. On the exponential side the same restriction removes the off-diagonal terms in \eqref{1.1}, leaving the product of the ordinary Cauchy kernels~\cite{Mac}. This proves \eqref{3.8}.

For layer variables $\vo$ let $Y(z)$ be the specialization
\begin{equation}\label{3.9}
 p_{a,k}(Y(z))=
 \frac{v_a^k-(1-r^k)\sum_{b<a}r^{(a-b-1)k}v_b^k-(zu_av_a)^k}{1-t^k}.
\end{equation}

\begin{proposition}\label{5}
For independent parameters,
\begin{equation}\label{3.10}
 G_T(Y(z)\mid\uo)=G_T(Y(0)\mid\uo)\prod_{b\in T}(1-zx_b).
\end{equation}
The factor $G_T(Y(0)\mid\uo)$ is nonzero over the field of the parameters. When every $v_a=1$, \eqref{3.9} becomes
\begin{equation}\label{3.11}
 p_{a,k}(Y(z))=\frac{r^{(a-1)k}-(zu_a)^k}{1-t^k}.
\end{equation}
\end{proposition}
\begin{proof}
By \eqref{1.1}, the part of \eqref{3.9} independent of $z$ gives $p'_{a,k}(Y(0))=v_a^k/(1-t^k)$. Moving the prime to $X$ in the remaining part gives
\[
 K(X,Y(z))=A(\vo^\rvs)B(-z\uo^\rvs\vo^\rvs)
\]
in the $X$ variables. Apply theorem~\ref{1} to $K(X,Y(0))$ with weights $\uo^\rvs$ and compare the coefficients of $G_{T^\rvs}$. The coefficient of $\prod_a v_a^{|\lambda^a|}$ at $z=0$ in $G_T(Y(0)\mid\uo)$ equals $\prod_a P_{\lambda^a}[1/(1-t)]$ by triangularity in layer degrees. It is nonzero by \eqref{2.12}. Summing the geometric progression proves \eqref{3.11}.
\end{proof}

Assuming the framing conjecture, Bourgine, Cassia and Stoyan~\cite{BCS} obtained the evaluation at \eqref{3.11}. For independent $v_a$ they also related the constant and highest coefficients in $z$. Equation \eqref{3.10} determines all intermediate coefficients. Conversely, inserting \eqref{3.10} into \eqref{3.8} and reversing both lists recovers the first identity of \eqref{1.5}. For example, $T=((2),(1))$ gives
\[
 G_T(Y(z)\mid\uo)=G_T(Y(0)\mid\uo)(1-zu_1)(1-zqu_1)(1-zu_2).
\]
Writing \eqref{3.10} without division also covers regular specializations at which the constant term vanishes.

At level two, take $\vo=(1,0)$, $Q=u_1/u_2$ and $\zeta=zu_1$. The two alphabets in \eqref{3.9} become
\[
 p_{1,k}=\frac{1-\zeta^k}{1-t^k},\qquad
 p_{2,k}=\frac{r^k-1}{1-t^k}.
\]
This is the topological locus of Zenkevich~\cite{ZenFac}. Reversing the order of the boxes within each row in his two numerator factors indexed by the empty partition gives
\[
 \prod_{c\in\lambda^1}(1-\zeta\chi_c)
 \prod_{c\in\lambda^2}(1-\zeta Q^{-1}\chi_c),
\]
in agreement with \eqref{3.10}. The orientation of $Q$ can be checked already in degree one. By \eqref{2.1},
\[
 G_{(\varnothing,(1))}=p_{2,1}+\frac{1-r}{1-Q}p_{1,1},\qquad
 G_{(\varnothing,(1))}(Y(z)\mid\uo)
 =\frac{(1-r)Q}{(1-t)(1-Q)}(1-\zeta/Q).
\]
Scaling both alphabets by $t/\zeta$ and letting $\zeta\to\infty$ gives $(p_{1,k},p_{2,k})=(1/(1-t^{-k}),0)$, the specialization studied by Kononov and Morozov~\cite{KM}. The formulas at these loci also determine the overall normalization. Proposition~\ref{5} determines the $z$-dependence for arbitrary $L$ and independent $\vo$, leaving the value at $z=0$ as a separate factor.

\subsection{The five-term relation and reversal}

The five-term relation of Garsia and Mellit~\cite{GM} admits a formulation in the quantum toroidal algebra~\cite{ZenPentagon}. We recall the higher-level relation proved by Bourgine, Cassia and Stoyan~\cite{BCS} and give another proof using lemma~\ref{2}. The same multiplication operators will determine the effect of reversing the layers. Set $M_n=[h^n]A(h\un)$. The conjugation in \eqref{2.7} gives
\begin{equation}\label{3.12}
 [H,M_n]=M_{n-1}\frac{[H,\Up]}{1-q},\qquad n\ge1.
\end{equation}
Indeed $A(h\un)^{-1} H A(h\un)$ is linear in $h$ and $M_1=\Up/(1-q)$. The identity fixes all entries of $M_n$ in the eigenbasis. Let $C(T)=\sum_{b\in T}x_b$. Then
\begin{equation}\label{3.13}
 (C(S)-C(T))(M_n)_{S,T}
 =\frac1{1-q}\sum_b x_b A_b(T)(M_{n-1})_{S,T+b}.
\end{equation}
At independent parameters the difference is nonzero for $|S|-|T|=n>0$. Induction shows that an entry vanishes unless $\lambda^a(T)\subseteq\lambda^a(S)$ for every $a$.

\begin{proposition}\label{6}
The higher-level five-term relation of~\cite{BCS}, with both sides inverted, reads
\begin{equation}\label{3.14}
 A(h\un)^{-1}\Delta_+(z) A(h\un)\Delta_+(z)^{-1}
 =\nabla A(-zh\un)\nabla^{-1}.
\end{equation}
Both sides are operator series on the completed space and specialize at all nonzero spectral parameters.
\end{proposition}
\begin{proof}
In $\Delta_+(z)M_n\Delta_+(z)^{-1}$ each nonzero entry acquires the product of $1-zx_b$ over the $n$ added boxes. Thus in the left side of \eqref{3.14} the coefficient of $h^n$ has $z$-degree at most $n$. Lemma~\ref{2}, followed by multiplication by $\Delta_+(z)^{-1}$, gives the reverse bound, namely the coefficient of $z^j$ has $h$-degree at most $j$. Only the diagonal remains. The coefficient of $(-z)^n h^n$ comes from the leading term in the added boxes and the constant term of $A(h\un)^{-1}$. It is $\nabla M_n\nabla^{-1}$. Regularity follows from theorem~\ref{1} and the unit constant term of $\Delta_+$.
\end{proof}

Acting on $1$, equation \eqref{3.14} gives
\[
 \Delta_+(z)A(h\un)=A(h\un)\nabla A(-zh\un).
\]
The explicit value of the second factor on the right requires \eqref{1.4}. The proof of theorem~\ref{1} uses the one-box rules independently of this five-term relation.

We now apply the reversal factor of~\cite{SchurFusion} to the principal evaluations in the two orders. Put
\begin{align}
 f_T(\uo)&=G_T(Y(0)\mid\uo)\quad\text{with \eqref{3.11}},\notag\\
 c_T(\uo)&=\prod_{a<b}
 \left(\prod_{v\in\lambda^a}\Psi_{\varnothing}(u_a\chi_v/u_b)^{-1}
       \prod_{w\in\lambda^b}\Psi_{\lambda^a}(u_b\chi_w/u_a)\right).
 \label{3.15}
\end{align}
We derive the change of normalization from \eqref{2.4} and \eqref{3.13}.

\begin{lemma}\label{7}
One has $f_T(\uo)=c_T(\uo) f_{T^\rvs}(\uo^\rvs)$ at independent parameters.
\end{lemma}
\begin{proof}
For an addition $v$ in layer $a$ let $A_v^\rvs(T)$ denote the coefficient of the same addition with both lists reversed. We claim that
\[
 \frac{A_v^\rvs(T)}{A_v(T)}
 =\frac{\prod_{c<a}\Psi_{\lambda^c}(x_v/u_c)}
        {\prod_{c>a}\Psi_{\lambda^c}(x_v/u_c)}
 =\frac{c_{T+v}(\uo)}{c_T(\uo)}.
\]
For a pair of layers $a<b$, an addition in the second layer adds precisely the factor $\Psi_{\lambda^a}$ in \eqref{3.15}. An addition in the first changes every factor for the second by $g(u_b\chi_w/(u_a\chi_v))$. Since $g(y)g(1/y)=1$, these changes together with the vacuum factor give the reciprocal $\Psi_{\lambda^b}$. Multiplication over pairs proves the ratio.

Since $M_0=1$ and $C(T)$ is unchanged on reversal, induction in \eqref{3.13} gives
\[
 (M_n^\rvs)_{S^\rvs,T^\rvs}=\frac{c_S}{c_T}(M_n)_{S,T}.
\]
Indeed each summand acquires the same product $(c_{T+v}/c_T)(c_S/c_{T+v})$. For $T$ empty, the original entry ending at $S$ is $\beta_S f_{S^\rvs}(\uo^\rvs)$ by \eqref{3.8}. The reversed one is $\beta_S f_S(\uo)$. This gives the claim.
\end{proof}

\section{A binomial sum for plane partitions}

Set
\begin{equation}\label{4.1}
 \uo=(1,r,\ldots,r^{L-1}),\qquad \uo^\rvs=(r^{L-1},\ldots,r,1).
\end{equation}
Let $\pi=(\lambda^1,\ldots,\lambda^L)$ run over the nested tuples $\lambda^1\supseteq\cdots\supseteq\lambda^L$. They are the plane partitions of height at most $L$. Write
\begin{equation}\label{4.2}
 P_\pi(z)=\prod_{(a,i,j)\in\pi}(1-zr^{a-1}q^{j-1}s^{i-1}),\qquad
 W_\pi=\frac{\beta_\pi f_\pi(\uo)^2}{c_\pi(\uo)}.
\end{equation}
Here $P_\pi(z)$ denotes a scalar polynomial in one variable. We use simplicity in the full tensor product for nested tuples and their one-box extensions, established in~\cite{SchurFusion}. We include the argument to justify specializing the Cauchy sum even when eigenvalues outside the nested sector coincide. The two insertions $P_\pi(z)$ and $P_\pi(w)$ come from the two orders in \eqref{3.8}.

\begin{theorem}\label{8}
For independent $q,t$ the eigenvalues of $\pi$ and $\pi^\rvs$ at the respective weights in \eqref{4.1} are simple in the full homogeneous component of degree $|\pi|$. Their principal evaluations are finite and nonzero. In the original order,
\begin{equation}\label{4.3}
 G_\pi\left(p_{a,k}=\frac{r^{(a-1)k}(1-z^k)}{1-t^k}\,\middle|\,\uo\right)
 = f_\pi(\uo) P_\pi(z).
\end{equation}
As a formal series in $h$,
\begin{equation}\label{4.4}
 \sum_\pi h^{|\pi|} W_\pi P_\pi(z)P_\pi(w)=
 \exp\left(\sum_{k\ge1}
 \frac{h^k (1-z^k)(1-w^k)}{k(1-q^k)(1-t^k)}
 \sum_{a=0}^{L-1}r^{ak}\right).
\end{equation}
The weights have a strictly positive limit as $t\to q$ for $0<q<1$, with the limit first taken in $\Q(q)$.
\end{theorem}

\subsection{Restriction to the nested tuples}

For a tuple $T$ in the original order put $n_a(d)=\#\{i:\lambda_i^a-i\ge d\}$ at every integer cut $d$. The following argument also gives the small extra regularity required for the restriction. At \eqref{4.1} the coefficient of $q^d$ in the Laurent polynomial $C(T)$ in $q,r$ is
\begin{equation}\label{4.5}
 \sum_{a=1}^L\sum_{j=\max(0,-d)}^{n_a(d)-1} r^{a-1-j}.
\end{equation}
Indeed the boxes on that diagonal have row numbers $j+1$. Multiplication by $1-r^{-1}$ recovers the multiset of $n_a(d)-a+1$ from \eqref{4.5}. For a nested tuple the displayed numbers are strictly decreasing in $a$. Adding one ordinary box in any layer increases just one of them by one at a single cut. There can then be a tie at only that cut.

For clarity, two consecutive unordered lists determine the numbers moving from each integer $k$ to $k+1$ when the cut decreases by one. If their multiplicities are $m_k,m'_k$, the numbers moving satisfy $m'_k=m_k-l_k+l_{k-1}$. This determines $l_k$ uniquely by finite support. Starting with labelled distinct entries, the moves thus have unique labels. The same is true in reverse starting with distinct final entries. The labels are known at both ends, where all $n_a(d)$ equal $0$ or $-d$, respectively. Reading from both ends to a possible single tied cut recovers every labelled list. This proves simplicity for a nested tuple and for every one-box extension of it. Reversing both layers and parameters preserves the assertion. A simple eigenvalue has a regular spectral projection by polynomial interpolation against the other roots. The column at its own label is the monic eigenvector by triangularity. In particular \eqref{3.10} specializes to \eqref{4.3}.

Write $F_\pi=G_{\pi^\rvs}(X\mid\uo^\rvs)$, and denote by $A_b^\rvs(\pi)$ the addition coefficient in that order, indexing $b$ in the original order. In \eqref{2.4} its product is over $c<a$. For $b=(a,i,j)$ addable in layer $a$ and $c<a$, every corner of $\lambda^c$ with content $j-i$ has row $\ell\ge i$. Indeed $\lambda^c\supseteq\lambda^a$ and every row preceding $i$ in $\lambda^a$ reaches column $j$. For such a corner $v$,
\begin{equation}\label{4.6}
 \chi_v/(x_b/u_c)=r^{i-\ell-(a-c)}.
\end{equation}
No denominator vanishes. The addition fails to preserve nesting exactly when $a>1$ and $b$ is absent in layer $a-1$. It is then addable there, and \eqref{4.6} makes the corresponding numerator zero. For a legal addition every addable corner of the same content in an earlier layer has $\ell>i$. All factors are then nonzero. Since the vectors for the forbidden additions are regular, we obtain
\begin{equation}\label{4.7}
 \Up F_\pi=\sum_{\pi+b\ {\rm nested}} A_b^\rvs(\pi) F_{\pi+b}.
\end{equation}
All coefficients in \eqref{4.7} have positive limits at $r=1$ for $0<q<1$. Different contents give limiting factors one. For equal contents let $m=\ell-i+a-c$. The limiting factors are $(m-1)/m$ for an addable corner and $(m+1)/m$ for a removable corner. The ordinary coefficient tends to one. The same check in \eqref{3.15} gives a positive finite limit for $c_\pi$. In its second product each tested box is already present in the earlier layer. An addable corner of its content must lie strictly below it, and a removable corner weakly below it. The inverse vacuum factors at content zero tend to $(b-a+i-1)/(b-a+i)$ for a box in row $i$ of layer $a<b$.

For the reversed weights there is a further cancellation,
\begin{equation}\label{4.8}
 \sum_a r^{(L-a)k}p'_{a,k}=\sum_a p_{a,k}.
\end{equation}
Taking the coefficient of $-z$ in \eqref{1.5}, with $\vo=h\un$, gives $H M_n1=\Up M_{n-1}1/(1-q)$ in this order. The operator $H$ is invertible in every positive degree, since each eigenvalue is a nonempty sum of Laurent monomials with positive coefficients. Thus \eqref{4.7} implies inductively that $M_n1$ is in the span of the $F_\pi$. Projection onto each simple line in \eqref{3.8} identifies its coefficient. We have proved
\begin{align}
 M_n1&=\sum_{|\pi|=n}\beta_\pi f_\pi(\uo) F_\pi,\notag\\
 (1-q)C(\pi)\beta_\pi f_\pi(\uo)&=
 \sum_{\pi-b\ {\rm nested}}A_b^\rvs(\pi-b)\beta_{\pi-b}f_{\pi-b}(\uo).
 \label{4.9}
\end{align}
The second formula starts from $f_{\empn}=1$. At $t=q$, $\beta_\pi\to1$ and $C(\pi)\to\sum_{(a,i,j)\in\pi}q^{j-i}>0$ for $0<q<1$. The recurrence proves the positive limit of $f_\pi$. Lemma~\ref{7} now applies at \eqref{4.1} and proves nonvanishing in both orders.

\subsection{The product and its Schur limit}

Apply $\Delta_+(z)$ in the reversed parameters to the sum of \eqref{4.9} over $n$, weighted by $h^n$. By \eqref{1.5} and \eqref{4.8} the result is
\begin{equation}\label{4.10}
 \sum_\pi h^{|\pi|}\beta_\pi f_\pi(\uo)P_\pi(z) F_\pi
 =\exp\left(\sum_{a,k}\frac{h^k(1-z^k)p_{a,k}}{k(1-q^k)}\right).
\end{equation}
Evaluate the $X$ alphabets at
\[
 p_{a,k}=\frac{r^{(a-1)k}-(wr^{L-a})^k}{1-t^k}.
\]
Proposition~\ref{5} gives $F_\pi=f_{\pi^\rvs}(\uo^\rvs)P_\pi(w)$ at this specialization. Lemma~\ref{7} and the sum of the displayed power sums give \eqref{4.4}. This completes the proof of theorem~\ref{8}.

At $z=w=0$, summing the geometric series in the logarithm of \eqref{4.4} gives
\[
 \sum_\pi h^{|\pi|}W_\pi
   =\prod_{a=0}^{L-1}\prod_{i,j\ge0}
         \frac{1}{1-hr^a q^i t^j}.
\]
Here the logarithm defines each coefficient in the parameter field. At $t=q$ and $0<h,q<1$ the product converges and is the normalizing constant for a probability measure.

Write $D_d(T)$ for the total number of boxes of content $j-i=d$ in the layers of $T$. Put $\Omega_\pi(q)=\lim_{t\to q}W_\pi$ and $S_\lambda(q)=s_\lambda(1,q,q^2,\ldots)$. The following identity can also be read from the orthogonal path decomposition in~\cite{SchurFusion}. Indeed, $D_d=\sum_a n_a(d)-L\max(0,-d)$, so fixing all the counts fixes the multiplicity of every site $\lambda_i^a-i$ across the layers. In the exterior model of~\cite{SchurFusion} with $N$ rows, the wedge at a common principal specialization transforms by $\det(g)^N$ under a change of colours $g$. The projection onto fixed site multiplicities commutes with this action, so Parseval's identity in the path basis applies separately to each list $D$. Here we give a direct proof by spectral projection.

\begin{corollary}\label{9}
For every finitely supported list $D$ of nonnegative integers indexed by $\Z$,
\begin{equation}\label{4.11}
 \sum_{\pi\ {\rm nested},\,D(\pi)=D}\Omega_\pi(q)
 =\sum_{T:\,D(T)=D}\ \prod_{a=1}^L S_{\lambda^a}(q)^2.
\end{equation}
The second sum is over all ordered $L$-tuples. For $0<q<1$ and $0<h<1$, weighting the left by $h^{|\pi|}$ and normalizing gives the same joint law of all diagonal counts as $L$ independent partitions with weights proportional to $h^{|\lambda|} S_\lambda(q)^2$.
\end{corollary}
\begin{proof}
Work at degree $n=\sum_d D_d$ and keep $q$ indeterminate. At $t=q$ the Hamiltonian in the reversed order is diagonal on products of Schur functions, with eigenvalue $\sum_d D_d(T)q^d$. Distinct lists give distinct Laurent polynomials. Separate the labels with list $D$ from the rest before taking the limit. The two corresponding monic factors of the characteristic polynomial of $H$ have resultant a unit at $t=q$. The polynomial in $H$ equal to one modulo the first factor and zero modulo the second is a regular projection onto the whole group. If the list is absent both sides vanish.

Apply this projection to $M_n1$ in \eqref{4.9} and evaluate at $p_{a,k}=r^{(a-1)k}/(1-t^k)$. The left side after expansion in the $F_\pi$ gives the left side of \eqref{4.11} in the limit, by lemma~\ref{7}. Alternatively take the limit of the projection and the input first. The ordinary Cauchy identity gives the coefficient $\prod_a S_{\lambda^a}(q)$ in $M_n1$, and evaluation supplies the same product again. This gives the right side. The identity holds for $0<q<1$ by the positive recurrence and the ordinary principal specialization. The normalizing series converges by \eqref{4.4} with $z=w=0$.
\end{proof}

\subsection{Conditional probabilities at height two}

Let $L=2$. For $D_0=D_1=1$ and all other counts zero, the only nested pair is $((2),\varnothing)$. Either ordinary layer can carry $(2)$ in \eqref{4.11}, giving weight $2S_{(2)}(q)^2$. For $D_0=2$ alone each layer carries one box and the weight is $1/(1-q)^4$.

Now fix $D_{-1}=D_1=1$, $D_0=2$ and $D_d=0$ for $|d|>1$. The two nested pairs are
\[
 \pi_A=((2,2),\varnothing),\qquad \pi_B=((2,1),(1)).
\]
The right side of \eqref{4.11} also includes $((2),(1,1))$ and the reversals of all three pairs. Put $a=S_{(2,2)}$, $b=S_{(2,1)}S_{(1)}$ and $c=S_{(2)}S_{(1,1)}$, with $q$ understood. The hook formula~\cite{Mac} gives $b/a=(1+q)^2/q$ and $c/a=(1+q+q^2)/q$, so $c=b-a$.

Triangularity gives $G_{\pi_A}=P_{(2,2)}(X_1)$, hence $f_{\pi_A}\to a$. In \eqref{3.15} only the two boxes of content zero contribute nontrivial limits to $c_{\pi_A}$. Their factors are $1/2$ and $2/3$. Equations \eqref{4.2} and \eqref{4.11} give
\[
 \Omega_{\pi_A}=3a^2,\qquad
 \Omega_{\pi_B}=2(a^2+b^2+c^2)-3a^2=(2b-a)^2 .
\]
At $q=1/2$ we have $b/a=9/2$. Conditioning on the counts cancels $h^4$, leaving probabilities $3/67$ and $64/67$ for $\pi_A$ and $\pi_B$. An empty second layer has conditional probability $1/67$ under the independent measure and $3/67$ under the nested measure. Thus the common law of the counts does not determine the law of the individual layers.

\section{Conclusion}

The proof of the framing conjecture of Bourgine, Cassia and Stoyan~\cite{BCS} rests on the separate bounds on the degrees of $v_a$ in \eqref{2.2}. On the vacuum, each exponent must attain its bound. Comparing the resulting spectral monomials with their reciprocals determines the coefficients in every layer. Setting $\vo=-\un$ in \eqref{1.4} supplies the vacuum equality that completes the proof of their higher-level Garsia--Haiman--Tesler identity.

For independent $\vo$, the same bounds determine every coefficient in \eqref{1.5} and hence the full $z$-dependence in \eqref{3.10}. The remaining factor $G_T(Y(0)\mid\uo)$ is given recursively by \eqref{4.9} for nested tuples at geometric weights with $\vo=\un$. The two-parameter sum \eqref{4.4} is formal for independent $q,t$. Its Schur limit for $0<q,h<1$ has the joint diagonal counts of a product Schur measure, although the individual layers have different laws.


\begin{thebibliography}{99}
\bibitem{Mac} I.G.~Macdonald, \emph{Symmetric Functions and Hall Polynomials}, second edition, Oxford Mathematical Monographs, Clarendon Press (1995).

\bibitem{BCS} J.-E.~Bourgine, L.~Cassia and A.~Stoyan, Generalized Macdonald functions and quantum toroidal $\mathfrak{gl}(1)$ algebra, preprint (2025). \ar{2508.19704v2}

\bibitem{GHT} A.M.~Garsia, M.~Haiman and G.~Tesler, \href{https://www.mat.univie.ac.at/~slc/s/s42garsia.html}{Explicit plethystic formulas for Macdonald $q,t$-Kostka coefficients}, S\'em. Lothar. Combin. \textbf{42} (1999) B42m.

\bibitem{FOS} M.~Fukuda, Y.~Ohkubo and J.~Shiraishi, Generalized Macdonald functions on Fock tensor spaces and duality formula for changing preferred direction, Commun. Math. Phys. \textbf{380} (2020) 1--70. \ar{1903.05905}

\bibitem{KM} Ya.~Kononov and A.~Morozov, On factorization of generalized Macdonald polynomials, Eur. Phys. J. C \textbf{76} (2016) 424. \ar{1607.00615}

\bibitem{ZenFac} Y.~Zenkevich, Refined toric branes, surface operators and factorization of generalized Macdonald polynomials, JHEP \textbf{09} (2017) 070. \ar{1612.09570}

\bibitem{FFJMM} B.~Feigin, E.~Feigin, M.~Jimbo, T.~Miwa and E.~Mukhin, Quantum continuous $\mathfrak{gl}_\infty$: tensor products of Fock modules and $W_n$ characters, Kyoto J.~Math. \textbf{51} (2011) 365--392. \ar{1002.3113}

\bibitem{FJMM} B.~Feigin, M.~Jimbo, T.~Miwa and E.~Mukhin, Quantum toroidal $\mathfrak{gl}_1$ algebra: plane partitions, Kyoto J.~Math. \textbf{52} (2012) 621--659. \ar{1110.5310}

\bibitem{Zen} Y.~Zenkevich, 3d field theory, plane partitions and triple Macdonald polynomials, JHEP \textbf{06} (2019) 012. \ar{1712.10300}

\bibitem{SchurFusion} W.~Zeng, \emph{Schur limits and fusion kernels for plane partitions}, companion manuscript.

\bibitem{LWYZ} F.~Liu, R.~Wang, J.~Yang and W.-Z.~Zhao, Generalized $\beta$ and $(q,t)$-deformed partition functions with $W$-representations and Nekrasov partition functions, Eur. Phys. J. C \textbf{84} (2024) 756. \ar{2405.11970}

\bibitem{Mickler} R.~Mickler, Nazarov--Sklyanin Lax operators at higher level, preprint (2026). \ar{2611.20373v2}

\bibitem{Denominators} W.~Zeng, \emph{Minimal denominators and additive limits of generalized Macdonald functions}, companion manuscript.

\bibitem{Resonance} W.~Zeng, \emph{Resonance and Jordan Blocks of Generalized Macdonald Operators}, companion manuscript.

\bibitem{GM} A.~Garsia and A.~Mellit, Five-term relation and Macdonald polynomials, J. Combin. Theory Ser. A \textbf{163} (2019) 182--194. \ar{1604.08655}

\bibitem{ZenPentagon} Y.~Zenkevich, On pentagon identity in Ding--Iohara--Miki algebra, \href{https://doi.org/10.1007/JHEP03(2023)193}{JHEP \textbf{03} (2023) 193}. \ar{2112.14687}
\end{thebibliography}
\end{document}